\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage[hmargin=1.1in,vmargin=1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\eps}{\varepsilon}
\newcommand{\Ex}{\mathbf E}
\newcommand{\cE}{\mathcal E}
\newcommand{\cD}{\mathcal D}
\newcommand{\Ent}{\operatorname{Ent}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\cc}[1]{\overline{#1}}

\title[Small-group independence of nonlinear waves]{How long small-group independence protects\\ the intensities of nonlinear waves}
\author{Chris Ozols}
\date{December 31, 2026}

\begin{document}

\begin{abstract}
Suppose that every small group of waves in a large collection has the statistics of independent waves, while the whole collection may be dependent. We study how long the intensities of the waves are protected against this hidden dependence. The model is the defocusing cubic Schr\"odinger equation with coupling $\lambda>0$ on a periodic three-dimensional box of side $L$, projected to finitely many Fourier modes with squared frequency at most one. Under the reference law the modes are independent centered circular complex Gaussians. Let $S$ be the sum of their variances, $N$ the number of modes with positive variance and $\mu=\lambda S/L^3$. If the initial law agrees with the reference law on every group of at most four modes, then for every $T\ge0$ the maximum over $[0,T]$ of the sum of all absolute intensity changes, divided by $N$, has mean at most $2(S/N)\sqrt\mu\,(1+2T)^2$. Agreement on groups of at most $2p$ modes, with a fixed $p\ge3$, gives a bound that stays small compared with $S/N$ for a longer time when $\mu$ is small. Agreement on groups of at most three modes does not even fix the initial rate of change of the mean intensities. For four waves of variance one at the corners of a resonant square and $0<\delta<1$, we give a law that agrees with the reference law on every three of them, has relative entropy between $\delta^2/1152$ and $\delta^2/32$ per mode, and moves mean intensity from two of the waves to the other two, at an initial rate of at least $\delta\mu/12$ per wave. This transfer shrinks with $\delta$. The bounds also hold for the equation without the projection. All theorems have been proved formally in Lean~4, where the existence and regularity of the solutions without the projection are taken from the literature. The question and the proofs were found by AI systems, as described in Section~\ref{sec:provenance}.
\end{abstract}

\maketitle

\section{Introduction}

The kinetic theory of waves predicts how energy spreads among many weakly interacting waves. Its derivations start from waves whose phases, and often also amplitudes, are chosen independently. For independent data, Deng and Hani~\cite{DH26} prove that the modes remain independent in the kinetic limit, up to a small multiple of the kinetic time. Formal derivations need less than full independence~\cite{CLN05,ES12,CDR18}. A test of independence on data would look at small groups of waves. We ask what such a test guarantees. Suppose that every group of $K$ waves has exactly the statistics of $K$ independent waves, but that the whole collection may be dependent in any way. We study how long the intensities are protected against this hidden dependence.

For $K=4$ the mean change of the intensities stays small compared with the mean initial intensity for a time that grows as the interaction gets weaker, and larger groups give a longer time (Theorems~\ref{thm:four} and~\ref{thm:even}). For $K=3$ the hidden dependence can change the mean intensities at a nonzero rate from the start (Theorem~\ref{thm:three}).

\subsection*{The model}
Let $L,\lambda>0$, and let $k_1,\dots,k_d$ be distinct elements of $(2\pi/L)\Z^3$ with $|k_j|\le1$, where $d\ge1$. We consider functions
\[
\psi(t,x)=L^{-3/2}\sum_{j=1}^da_j(t)\,e^{ik_j\cdot x},\qquad x\in(\R/L\Z)^3,
\]
that solve the defocusing cubic Schr\"odinger equation projected to these modes,
\begin{equation}\label{eq:nls}
i\partial_t\psi=-\Delta\psi+\lambda\,\Pi(|\psi|^2\psi).
\end{equation}
Here $\Pi$ is the orthogonal projection onto the span of the functions $e^{ik_j\cdot x}$. So interactions that would create other wave numbers are discarded. With $g=\lambda/L^3$, the equation for the amplitudes $a_j$ is
\begin{equation}\label{eq:ode}
i a_j'=|k_j|^2a_j+g\,C_j(a),\qquad C_j(a)=\sum_{k_l-k_m+k_r=k_j}a_l\,\cc{a_m}\,a_r .
\end{equation}
We call $|a_j|^2$ the intensity of mode $j$ and write $M(a)=\sum_j|a_j|^2$. For a solution $a$ let $\alpha_j(t)=e^{-i|k_j|^2t}a_j(0)$ be the amplitudes of the free wave with the same initial value. We use the quantities
\begin{gather}
\cE(t)=\sum_j(1+|k_j|^2)\,|a_j(t)-\alpha_j(t)|^2+\frac\lambda2\int|\psi(t,x)|^4\,dx ,\label{eq:E}\\
\cD(T)=\max_{0\le t\le T}\sum_j\bigl||a_j(t)|^2-|a_j(0)|^2\bigr| .\label{eq:D}
\end{gather}

The initial value $a(0)\in\C^d$ is random. Let $n_1,\dots,n_d\ge0$ with $S=\sum_jn_j>0$. Under the \emph{reference law} $Q$ the $a_j$ are independent, and the real and imaginary parts of $a_j$ are independent centered Gaussians of variance $n_j/2$. So $\Ex_Q|a_j|^2=n_j$, and $a_j=0$ if $n_j=0$. Let $N\ge1$ be the number of modes with $n_j>0$. Then $S/N$ is the mean variance of the excited modes. Let $\mu=gS=\lambda S/L^3$. This is the size of the nonlinear frequency shift. We say that a probability law $P$ on $\C^d$ \emph{matches groups of $K$} if every set of at most $K$ of the variables $a_j$ has the same joint law under $P$ and under $Q$. In other words, the $a_j$ are $K$-wise independent with the right Gaussian marginals. If $d\le K$, this means $P=Q$. The relative entropy is $\Ent(P|Q)=\Ex_P\log(dP/dQ)$, with the natural logarithm, if $P$ has a density with respect to $Q$, and $+\infty$ otherwise.

\subsection*{Results}

\begin{theorem}\label{thm:four}
{\rm(a)} For every $x\in\C^d$ there is exactly one solution $a\colon\R\to\C^d$ of~\eqref{eq:ode} with $a(0)=x$. For every $t$ the value $a(t)$ depends continuously on $x$. The mass $M(a)$ and the energy $\sum_j|k_j|^2|a_j|^2+\frac\lambda2\int|\psi|^4dx$ are constant in time.

{\rm(b)} Let $a(0)$ have a law $P$ that matches groups of four. Then for every $T\ge0$ the maximum of $\cE$ on $[0,T]$ and $\cD(T)$ are integrable, and
\begin{equation}\label{eq:four}
\Ex_P\max_{0\le t\le T}\cE(t)\le S\mu\,(1+2T)^4,\qquad
\frac1N\,\Ex_P\,\cD(T)\le2\,\frac SN\,\sqrt\mu\,(1+2T)^2 .
\end{equation}
\end{theorem}

\begin{theorem}\label{thm:even}
Let $p\ge2$ be an integer, and let $a(0)$ have a law $P$ that matches groups of $2p$. For $T\ge0$ put
\[
B_p(\mu,T)=(2+128\,T)\,\mu+\tfrac12\,256^p\,p!\,\mu^{p-1}\,T^{2p} .
\]
Then the maximum of $\cE$ on $[0,T]$ and $\cD(T)$ are integrable, and
\begin{equation}\label{eq:even}
\Ex_P\max_{0\le t\le T}\cE(t)\le S\,B_p(\mu,T),\qquad
\frac1N\,\Ex_P\,\cD(T)\le2\,\frac SN\,\sqrt{B_p(\mu,T)} .
\end{equation}
\end{theorem}

Theorem~\ref{thm:four}(a) is standard. The bounds in both theorems are short applications of a known method: $\cE$ is a modified energy from the theory of random initial data, see Oh, Okamoto and Pocovnicu~\cite[(1.13)]{OOP19}, and we add the remark that only moments of degree at most $K$ are used.

The sums in~\eqref{eq:E} and~\eqref{eq:D} contain all modes, also those that are empty at the start. The only condition on $P$ is the one on small groups. In particular, $P$ need not have a density with respect to $Q$. Since $M$ is constant, $\frac1N\Ex_P\cD(T)\le2S/N$ always holds. So the bounds for $\cD$ say something only if $\sqrt\mu(1+2T)^2<1$ or $B_p(\mu,T)<1$. If $\mu\to0$ and $S/N$ stays bounded, they tend to $0$ for $T=o(\mu^{-1/4})$ and, for fixed $p$, for $T=o(\mu^{-(p-1)/(2p)})$. The theorems apply to $P=Q$ as well. So in the protected time the intensities stay near their initial values also for independent waves.

The next theorem concerns four waves. Let $L=4\pi$ and
\begin{equation}\label{eq:square}
k_0=\tfrac12(0,0,1),\quad k_1=\tfrac12(1,0,1),\quad k_2=\tfrac12(0,1,1),\quad k_3=\tfrac12(1,1,1).
\end{equation}
These are the corners of a square with $k_0+k_3=k_1+k_2$. The numbers $|k_j|^2$ are $\frac14,\frac12,\frac12,\frac34$, so that also $|k_0|^2+|k_3|^2=|k_1|^2+|k_2|^2$. Let $n_j=1$ for all $j$. Then $S=N=4$ and $\mu=4\lambda/L^3$. Let $\eps_0=\eps_3=1$ and $\eps_1=\eps_2=-1$, and for $a\in\C^4$ let
\[
J(a)=\im(a_1a_2\cc{a_0}\cc{a_3}),\qquad h(a)=\frac{8J(a)}{16+J(a)^2} .
\]

\begin{theorem}\label{thm:three}
Let $0<\delta<1$, and let $P_\delta$ be the measure on $\C^4$ with density $1+\delta h$ with respect to $Q$.
\begin{enumerate}
\item[(a)] The density is positive, and $P_\delta$ is a probability law. It matches groups of three, but not groups of four.
\item[(b)] $\delta^2/1152\le\frac14\Ent(P_\delta|Q)\le\delta^2/32$.
\item[(c)] $J$ is integrable under $P_\delta$, and $J_\delta:=\Ex_{P_\delta}J\ge\delta/12$.
\item[(d)] Let $\lambda>0$, let $a$ be the solution of~\eqref{eq:ode} for the wave numbers~\eqref{eq:square}, and let $\Delta_j(t)=|a_j(t)|^2-|a_j(0)|^2$. For all $t\ge0$ and all $j$ the function $\Delta_j(t)$ is integrable under $Q$ and $P_\delta$,
\[
\Ex_Q\Delta_j(t)=0,\qquad
\bigl|\eps_j\Ex_{P_\delta}\Delta_j(t)-\mu t\,J_\delta\bigr|\le6\,\delta\,(\mu t)^2,
\]
and $\eps_j\Ex_{P_\delta}\Delta_j(t)\ge\delta\mu t/24$ if $\mu t\le1/144$.
\end{enumerate}
\end{theorem}

So the shortest and the longest wave gain intensity on average, and the two others lose the same amount, although any three of the waves are independent at the start. For independent waves the mean intensities do not change at all. Four matched modes exclude such an effect at first order in time. This is the known fact that the first-order term vanishes for random phases (compare~\cite{ZS67}), and we only note that groups of four are enough for it.

\begin{proposition}\label{prop:rate}
If $P$ matches groups of four, then in the setting of Theorem~\ref{thm:four} every function $t\mapsto\Ex_P|a_j(t)|^2$ is differentiable at $t=0$ with derivative $0$.
\end{proposition}

For the law $P_\delta$ the derivative from the right at $t=0$ is $\eps_j\mu J_\delta\ne0$ by Theorem~\ref{thm:three}(d). This is the sense in which three matched modes are not enough. The last theorem says that the projection in~\eqref{eq:nls} is not essential for the bounds.

\begin{theorem}\label{thm:full}
Let $k_1,\dots,k_d$ and $a(0)$ be as above, and let $\psi$ be the global smooth solution of $i\partial_t\psi=-\Delta\psi+\lambda|\psi|^2\psi$ on $(\R/L\Z)^3$ that has the initial amplitudes $a_j(0)$ at the wave numbers $k_j$ and $0$ at all others. Then the statements in Theorem~\ref{thm:four}{\rm(b)} and Theorem~\ref{thm:even} hold if the sums in~\eqref{eq:E} and~\eqref{eq:D} are taken over all wave numbers in $(2\pi/L)\Z^3$.
\end{theorem}

\subsection*{Limits of the result}
As far as we know, the question that started this work is still open. In it all modes with $|k|\le1$ are excited, with variances given by a fixed smooth positive function that is not an equilibrium, $\lambda=L^{-1/2}$, the law $P$ matches groups of four, and $\Ent(P|Q)=o(N)$. The question is whether the difference between smooth averages of the intensities at the kinetic time $tL$, for small fixed $t>0$, and their means under $Q$ tends to $0$ in $P$-probability as $L\to\infty$. Here $\mu$ is of order $L^{-1/2}$, and Theorem~\ref{thm:four} reaches only times $o(L^{1/8})$. Theorem~\ref{thm:three} does not show a fixed change at vanishing information per wave: the mean transfer is at most of order $\delta$, and the entropy per mode is of order $\delta^2$. It also does not show that the time in Theorem~\ref{thm:four} is the best possible. In fact, since $dP_\delta\le2\,dQ$, the bounds~\eqref{eq:four} hold for $P_\delta$ with an additional factor $2$. Results of the AI systems on large sparse families of resonant rectangles, on longer protection by large groups and on the release of interaction energy into short waves are not part of this paper.

\subsection*{Related work}
\emph{Independence.} Buckmaster, Germain, Hani and Shatah~\cite{BGHS21} start from independent, uniformly distributed phases and describe the mean intensities on a time interval that is short compared with the kinetic time. Deng and Hani~\cite{DH26} also treat data with randomly chosen variances and state a conjecture for more general dependent data. For three-wave systems with independent phases, Choi, Lvov and Nazarenko~\cite[Section~5]{CLN05} derive formally that the amplitudes in groups of $m$ modes stay nearly independent if they are independent in groups of $m+1$ modes at the start. Eyink and Shi~\cite[Section~2]{ES12} for three-wave systems, and Chibbaro, Dematteis and Rondoni~\cite[Section~2]{CDR18} for four-wave systems, note that the law of large numbers for the spectrum needs only a condition on pairs of amplitudes. They still assume independent phases at the start. Shavit and Falkovich~\cite{FS20} study the mutual information between modes in weak turbulence.

\emph{Phases and resonant quartets.} For a three-wave system, Zaslavski\u\i{} and Sagdeev~\cite[(1.15)]{ZS67} find that initial phase correlations change the intensities at first order in the coupling, while the kinetic term has second order. This is the mechanism behind Theorem~\ref{thm:three}. For the cubic Schr\"odinger equation the resonant interactions are given by rectangles of wave numbers. Colliander, Keel, Staffilani, Takaoka and Tao~\cite[Section~2]{CKSTT10} used them to build solutions on the two-dimensional torus whose energy moves to high frequencies. After the linear phases are removed, our equations for four waves are the case of one rectangle in~\cite[(2.14)]{CKSTT10}, up to a common phase and a change of the scale and direction of time. That the rate of exchange in a quartet is proportional to the sine of the phase combination in $J$ is known, see Leblanc~\cite[(2.1)]{Leb24}. Resonant quartets in a model equation were already considered by Bretherton~\cite{Bre64}. What we add is the law $P_\delta$, which hides this phase combination from every group of three.

\emph{Rare events and particles.} The question about small information is linked to the probability of rare spectra under $Q$. Guioth, Bouchet and Eyink~\cite{GBE22} derive formally a large deviation principle for the spectrum under the random phase approximation, and Douet and Bouchet~\cite{DB26} a simplified form for isotropic and local interactions, assuming that phases mix rapidly. For hard spheres, Bodineau, Gallagher, Saint-Raymond and Simonella~\cite[Section~4.2]{BGSS18} construct asymptotically independent initial data that do not follow the Boltzmann equation at first. For Coulomb interactions, Rosenzweig~\cite{Ros26} gives initial laws whose fixed marginals have vanishing relative entropy but which do not follow the Vlasov equation.

\section{Preparations}\label{sec:prep}

We write $\av f=L^{-3}\int f\,dx$ for the mean over the box and $F_b(x)=\sum_jb_je^{ik_j\cdot x}$ for $b\in\C^d$. Since the $k_j$ are distinct,
\begin{equation}\label{eq:four-id}
\av{\cc{F_b}F_a}=\sum_j\cc{b_j}a_j,\qquad \av{\cc{F_b}\,|F_a|^2F_a}=\sum_j\cc{b_j}\,C_j(a).
\end{equation}
In particular $\av{|F_a|^2}=M(a)$ and $\sum_j\cc{a_j}C_j(a)=\av{|F_a|^4}$. For $\psi=L^{-3/2}F_a$ we have $\frac\lambda2\int|\psi|^4dx=\frac g2\av{|F_a|^4}$.

\begin{proof}[Proof of Theorem~\ref{thm:four}(a)]
The right side of~\eqref{eq:ode} is a polynomial in the real and imaginary parts of the $a_j$. So there is a unique local solution, which depends continuously on $x$. By~\eqref{eq:ode} and~\eqref{eq:four-id},
\[
\frac{d}{dt}M(a)=2\re\sum_j\cc{a_j}a_j'=2\re\Bigl(-i\Bigl(\sum_j|k_j|^2|a_j|^2+g\av{|F_a|^4}\Bigr)\Bigr)=0 .
\]
Hence solutions stay bounded and exist for all times. Moreover $\frac{d}{dt}\av{|F_a|^4}=4\re\av{\cc{F_{a'}}|F_a|^2F_a}=4\re\sum_j\cc{a_j'}C_j(a)$. So the derivative of the energy is
\[
2\re\sum_j\cc{a_j'}\bigl(|k_j|^2a_j+gC_j(a)\bigr)=2\re\sum_ji|a_j'|^2=0 .\qedhere
\]
\end{proof}

\begin{lemma}\label{lem:energy}
Let $a$ be a solution of~\eqref{eq:ode}, let $u=F_{a(t)}$ and $v=F_{\alpha(t)}$, and let $w=F_b$ with $b_j=\frac12(1+|k_j|^2)\,\alpha_j(t)$. Then
\begin{gather}
\av{|u-v|^2}+\tfrac g2\av{|u|^4}\le\cE(t),\qquad \cE(0)=\tfrac g2\av{|F_{a(0)}|^4},\label{eq:lower}\\
\cE'(t)\le4g\,\av{|u|^3|w|},\label{eq:deriv}\\
\cD(T)\le2\Bigl(M(a(0))\max_{0\le t\le T}\cE(t)\Bigr)^{1/2}.\label{eq:DE}
\end{gather}
\end{lemma}

\begin{proof}
By~\eqref{eq:four-id}, $\av{|u-v|^2}=\sum_j|a_j-\alpha_j|^2$. This gives~\eqref{eq:lower}, since $\alpha(0)=a(0)$. Expanding the squares in~\eqref{eq:E}, we get
\[
\cE=\Bigl(\sum_j(1+|k_j|^2)|a_j|^2+\tfrac g2\av{|u|^4}\Bigr)+\sum_j(1+|k_j|^2)|\alpha_j|^2-2\re\sum_j(1+|k_j|^2)\cc{\alpha_j}a_j .
\]
The first bracket is the sum of mass and energy, so it is constant. The second sum is constant because $|\alpha_j|$ is. Since $\alpha_j'=-i|k_j|^2\alpha_j$, equation~\eqref{eq:ode} gives $(\cc{\alpha_j}a_j)'=-ig\,\cc{\alpha_j}C_j(a)$. With~\eqref{eq:four-id} we obtain
\[
\cE'=-2g\im\sum_j(1+|k_j|^2)\cc{\alpha_j}C_j(a)=-4g\im\av{\cc w\,|u|^2u}\le4g\av{|u|^3|w|}.
\]
For~\eqref{eq:DE} we use $|a_j(0)|=|\alpha_j(t)|$, $M(a(t))=M(a(0))$ and the Cauchy--Schwarz inequality:
\[
\sum_j\bigl||a_j|^2-|\alpha_j|^2\bigr|\le\sum_j|a_j-\alpha_j|\,(|a_j|+|\alpha_j|)\le\cE(t)^{1/2}\cdot2M(a(0))^{1/2}. \qedhere
\]
\end{proof}

\begin{lemma}\label{lem:moments}
Let $m\ge1$ be an integer, let $P$ match groups of $2m$, and let $c\in\C^d$. Then
\[
\Ex_P\Bigl|\sum_jc_ja_j(0)\Bigr|^{2m}=m!\,\Bigl(\sum_j|c_j|^2n_j\Bigr)^m .
\]
In particular, $\Ex_P\av{|v(t)|^{2m}}\le m!\,S^m$ and $\Ex_P\av{|w(t)|^{2m}}\le m!\,S^m$ for all $t$, with $v$ and $w$ as in Lemma~\ref{lem:energy}.
\end{lemma}

\begin{proof}
Under $Q$ the sum is a centered circular complex Gaussian of variance $V=\sum_j|c_j|^2n_j$. If $V>0$, its squared modulus is exponentially distributed with mean $V$, and its $m$th moment is $m!V^m$. The power is a linear combination of products of $2m$ factors $a_j(0)$ or $\cc{a_j(0)}$. Each product contains at most $2m$ different modes and is integrable under $Q$, so it has the same mean under $P$ and $Q$. At a fixed point $x$ and time $t$, $v$ and $w$ are such sums with $|c_j|\le1$, because $\frac12(1+|k_j|^2)\le1$. The last claim follows by averaging over $x$.
\end{proof}

Let $P$ match groups of four. Then Lemma~\ref{lem:moments} and~\eqref{eq:lower} give
\begin{equation}\label{eq:start}
\Ex_PM(a(0))=S,\qquad \Ex_P\,\cE(0)=\tfrac g2\cdot2S^2=\mu S .
\end{equation}
By Theorem~\ref{thm:four}(a) the functions $\cE(t)$ are continuous in $a(0)$ and in $t$, so their maxima, which are suprema over rational times, are measurable, and so is $\cD(T)$. By~\eqref{eq:DE} and the Cauchy--Schwarz inequality,
\begin{equation}\label{eq:DP}
\Ex_P\,\cD(T)\le2\Bigl(S\;\Ex_P\max_{0\le t\le T}\cE(t)\Bigr)^{1/2}.
\end{equation}
So in Theorems~\ref{thm:four} and~\ref{thm:even} it is enough to prove the bounds for $\cE$.

\section{Protection by four and by $2p$ matched modes}

\begin{proof}[Proof of Theorem~\ref{thm:four}(b)]
Let $\eta(t)=1+2t$. The inequality between the weighted arithmetic and geometric means gives $4u^3y\le3u^4+y^4$ for $u,y\ge0$. With $y=\eta|w|$ we get $4|u|^3|w|\le3|u|^4/\eta+\eta^3|w|^4$. By~\eqref{eq:deriv} and~\eqref{eq:lower},
\[
\cE'\le\frac{3g}\eta\av{|u|^4}+g\eta^3\av{|w|^4}\le\frac6\eta\,\cE+g\eta^3\av{|w|^4}.
\]
Since $\eta'=2$, this means that $(\cE/\eta^3)'\le g\av{|w|^4}$. Hence
\[
\max_{0\le t\le T}\cE(t)\le(1+2T)^3\Bigl(\cE(0)+g\int_0^T\av{|w(t)|^4}\,dt\Bigr).
\]
We take the mean and use~\eqref{eq:start} and $\Ex_P\av{|w|^4}\le2S^2$. The result is at most $(1+2T)^3(\mu S+2\mu ST)=S\mu(1+2T)^4$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:even}]
We first show the following inequality. Let $g,R>0$ and let $u,v,w,r\ge0$ be numbers with $u\le v+r$. Then
\begin{equation}\label{eq:cases}
4gu^3w\le\frac8R\Bigl(r^2+\frac g2u^4\Bigr)+8g\,(3v^4+w^4)+4gR^3(gR^2)^{p-2}w^{2p}.
\end{equation}
\begin{enumerate}
\item[(i)] If $u\le2v$, then $4gu^3w\le32gv^3w\le8g(3v^4+w^4)$.
\item[(ii)] Let $u>2v$ and $gR^2w^2\le1$. Then $u<2r$, and $\sqrt g\,w\le1/R$. So $4gu^3w\le\frac4R\sqrt g\,u^3\le\frac2R(gu^4+u^2)\le\frac2R(gu^4+4r^2)$, which is at most the first term in~\eqref{eq:cases}.
\item[(iii)] Let $gR^2w^2>1$ and $u\ge Rw$. Then $4gu^3w\le\frac{4g}Ru^4$, which is at most the first term.
\item[(iv)] Let $gR^2w^2>1$ and $u<Rw$. Then $4gu^3w\le4gR^3w^4\le4gR^3w^4(gR^2w^2)^{p-2}$, which is the last term.
\end{enumerate}

Let $T>0$ and $\cE^*=\max_{[0,T]}\cE$. We apply~\eqref{eq:cases} with $R=16T$ to the absolute values of $u$, $v$, $w$ and $u-v$ at every point, take the mean, and use~\eqref{eq:deriv} and~\eqref{eq:lower}. The first term in~\eqref{eq:cases} contributes at most $\frac8R\cE\le\cE^*/(2T)$ to $\cE'$. Integrating over $[0,t]$ with $t\le T$, we get
\[
\cE^*\le\cE(0)+\tfrac12\cE^*+8g\int_0^T\av{3|v|^4+|w|^4}\,dt+4gR^3(gR^2)^{p-2}\int_0^T\av{|w|^{2p}}\,dt .
\]
We subtract $\frac12\cE^*$, multiply by $2$ and take the mean. By~\eqref{eq:start} and Lemma~\ref{lem:moments} with $m=2$ and $m=p$,
\[
\Ex_P\cE^*\le2\mu S+16gT\cdot8S^2+8g^{p-1}R^{2p-1}\,T\,p!\,S^p .
\]
The first two terms are $S(2+128T)\mu$. The last one is $S\cdot8\cdot16^{2p-1}p!\,\mu^{p-1}T^{2p}$, and $8\cdot16^{2p-1}=\frac12\,256^p$. This proves the claim for $T>0$. For $T=0$ it follows from~\eqref{eq:start}.
\end{proof}

\section{Four waves}\label{sec:three}

\begin{proof}[Proof of Theorem~\ref{thm:three}(a)--(c)]
Let $Z=a_1a_2\cc{a_0}\cc{a_3}$, so $J=\im Z$. From $(|J|-4)^2\ge0$ we get $|h|\le1$. So the density $f=1+\delta h$ lies between $1-\delta>0$ and $1+\delta<2$. The substitution $a_j\mapsto-a_j$ for a single $j$ preserves $Q$ and changes the sign of $J$ and $h$. Hence $\Ex_Qh=\Ex_QJ=0$, and $P_\delta$ is a probability law. If a bounded function $\varphi$ depends only on three of the variables, we apply this to the fourth one and get $\Ex_Q\varphi h=0$, that is, $\Ex_{P_\delta}\varphi=\Ex_Q\varphi$. So $P_\delta$ matches groups of three.

By Lemma~\ref{lem:moments} for $Q$, $\Ex_Q|a_j|^2=1$ and $\Ex_Q|a_j|^4=2$. Also $\Ex_Qa_j^2=0$, because the law of $a_j$ does not change under rotations. By independence, $\Ex_Q|Z|^2=1$, $\Ex_QZ^2=0$ and $\Ex_Q|Z|^4=16$. Since $J^2=\frac12(|Z|^2-\re Z^2)$, this gives $\Ex_QJ^2=\frac12$ and $\Ex_QJ^4\le16$. For $y\ge0$ we have
\[
\frac{8y}{16+y}-\frac y3+\frac{16y+y^2}{288}=\frac{y\,(y-32)^2}{288\,(16+y)}\ge0 .
\]
With $y=J^2$ it follows that $\Ex_QhJ\ge\frac16-\frac{8+16}{288}=\frac1{12}$, and therefore $J_\delta=\delta\,\Ex_QhJ\ge\delta/12$. This proves (c). Since $\Ex_QJ=0$, the laws $P_\delta$ and $Q$ of all four variables are different, which completes the proof of (a).

For (b) we need bounds for $\Ex_Qh^2$. By the Cauchy--Schwarz inequality $\frac1{144}\le\Ex_Qh^2\,\Ex_QJ^2=\frac12\Ex_Qh^2$, and $|h|\le\frac12|J|$ gives $\Ex_Qh^2\le\frac18$. So $\frac1{72}\le\Ex_Qh^2\le\frac18$. For $0<y\le2$ we have
\[
\tfrac14(y-1)^2\le y\log y-y+1\le(y-1)^2 .
\]
The upper bound follows from $\log y\le y-1$. The difference between the middle and the left side vanishes at $y=1$, and its derivative is $\log y-\frac12(y-1)$. This is at most $\frac12(y-1)\le0$ for $y\le1$, and for $1\le y\le2$ it is at least $1-\frac1y-\frac12(y-1)=(y-1)(\frac1y-\frac12)\ge0$. Now put $y=f$ and take the mean under $Q$. Since $\Ex_Qf=1$ and $\Ent(P_\delta|Q)=\Ex_Qf\log f$, we get $\frac14\delta^2\,\Ex_Qh^2\le\Ent(P_\delta|Q)\le\delta^2\,\Ex_Qh^2$, and (b) follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:three}(d)]
Let $X_j=|a_j|^2$ and $M=\sum_jX_j$. Among the sums $k_l+k_r$ with $l\le r$ the only coincidence is $k_0+k_3=k_1+k_2$. So the terms in $C_j(a)$ are those with $l=j$ or $r=j$ and two more that come from this coincidence:
\begin{equation}\label{eq:C}
\begin{aligned}
C_0&=(2M-X_0)a_0+2a_1a_2\cc{a_3},&\qquad C_3&=(2M-X_3)a_3+2a_1a_2\cc{a_0},\\
C_1&=(2M-X_1)a_1+2a_0a_3\cc{a_2},&\qquad C_2&=(2M-X_2)a_2+2a_0a_3\cc{a_1}.
\end{aligned}
\end{equation}
Since $X_j'=2g\im(\cc{a_j}C_j)$ and $4g=\mu$, we obtain $X_0'=X_3'=\mu J$ and $X_1'=X_2'=-\mu J$. So the function $s(t)=\eps_j\Delta_j(t)$ does not depend on $j$, and
\begin{equation}\label{eq:s}
s(0)=0,\qquad s'(t)=\mu J(a(t)),\qquad |s(t)|\le M .
\end{equation}
Here $M$ is constant in time and integrable under $Q$, and $P_\delta\le2Q$. So the $\Delta_j(t)$ are integrable.

\emph{The mean under $Q$.} Let $b_j(t)=e^{i|k_j|^2t}a_j(t)$. Because of $|k_0|^2+|k_3|^2=|k_1|^2+|k_2|^2$, the phases cancel in~\eqref{eq:C}, and $ib_j'=g\,C_j(b)$. Let $\sigma$ be the permutation of the four coordinates that exchanges $0$ with $1$ and $2$ with $3$. By~\eqref{eq:C}, $C(\sigma b)=\sigma C(b)$. So if the initial value is changed from $x$ to $\sigma x$, then $b(t)$ is changed to $\sigma b(t)$, and $s(t)=X_0(t)-X_0(0)$ is changed to $X_1(t)-X_1(0)=-s(t)$. Since $\sigma$ preserves $Q$, $\Ex_Qs(t)=0$.

\emph{The remainder.} Let $q=X_0+X_3$ and $q'=X_1+X_2$, so $q+q'=M$. We have $Z=b_1b_2\cc{b_0}\cc{b_3}$. From $b_j'=-ig\,C_j(b)$ and~\eqref{eq:C} we get
\[
Z'=ig\,(q'-q)\,Z+2ig\,(q\,X_1X_2-q'\,X_0X_3).
\]
Here $|Z|=(X_0X_3)^{1/2}(X_1X_2)^{1/2}\le\frac14qq'$, and both products in the last bracket lie between $0$ and $\frac14Mqq'$. So
\[
|J'|\le|Z'|\le\tfrac14gMqq'+\tfrac12gMqq'=\tfrac34gMqq'\le\tfrac3{16}gM^3=\tfrac3{64}\mu M^3 .
\]
Integrating this twice with~\eqref{eq:s}, we find
\[
|s(t)-\mu tJ(a(0))|\le\tfrac3{128}(\mu t)^2M^3\qquad(t\ge0).
\]
Under $Q$ the number $M$ is a sum of four independent exponential variables with mean $1$, so $\Ex_QM^3=4\cdot5\cdot6=120$. Since $s(t)$ and $J(a(0))$ have mean $0$ under $Q$,
\[
\bigl|\Ex_{P_\delta}s(t)-\mu tJ_\delta\bigr|=\delta\,\bigl|\Ex_Q\,h\cdot\bigl(s(t)-\mu tJ(a(0))\bigr)\bigr|\le\delta\cdot\tfrac{360}{128}(\mu t)^2\le3\,\delta\,(\mu t)^2 .
\]
This is stronger than the claim. If $\mu t\le\frac1{144}$, then with (c) we get $\Ex_{P_\delta}s(t)\ge\frac1{12}\delta\mu t-6\delta(\mu t)^2\ge\frac1{24}\delta\mu t$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:rate}]
By~\eqref{eq:ode}, $\frac{d}{dt}|a_j|^2=2g\im(\cc{a_j}C_j(a))$. This is bounded by $2gd^2M^2$, and $M$ is constant in time with $\Ex_PM^2<\infty$. By dominated convergence, the derivative of $\Ex_P|a_j(t)|^2$ at $t=0$ exists and is the mean of $2g\im(\cc{a_j}C_j(a))$ at $t=0$. This is a sum of terms with at most four modes, so we can replace $P$ by $Q$. Under $Q$ the modes with $n_j=0$ vanish, and the phases of the other modes are independent and uniform. So $\Ex_Q\cc{a_j}a_l\cc{a_m}a_r=0$, unless the pair $(l,r)$ is equal to $(j,m)$ or $(m,j)$. In this case the product is $|a_j|^2|a_m|^2$, and its imaginary part is $0$.
\end{proof}

\section{The equation without the projection}

\begin{proof}[Proof of Theorem~\ref{thm:full}]
The function $\lambda^{1/2}L\,\psi(L^2t,Lx)$ solves the same equation on the torus of side $1$ with $\lambda=1$. For this equation Bourgain~\cite{Bou93} constructed local solutions in $H^1$. Mass and energy are conserved~\cite[(1.3)]{BGT05}, and both terms of the energy are nonnegative. So the $H^1$ norm stays bounded, and the solutions are global. As explained in~\cite[pp.~2--3]{BGT05}, they are unique, regularity is propagated, and the solution depends continuously on the initial value in $H^1$. In our case the initial value is a trigonometric polynomial, so the solution is smooth.

Let $a_k(t)$, $k\in(2\pi/L)\Z^3$, be the amplitudes of $\psi(t)$. They satisfy~\eqref{eq:ode} with sums over all wave numbers, and~\eqref{eq:four-id} holds for smooth functions. All sums converge absolutely, because $\psi(t)$ is smooth. The functions $v$ and $w$ in Lemma~\ref{lem:energy} contain only the wave numbers $k_1,\dots,k_d$. So Lemma~\ref{lem:moments} applies to them without change, and the proof of Lemma~\ref{lem:energy} remains valid. For every $t$, $\cE(t)$ and the sum in~\eqref{eq:D} are continuous functions of $a(0)\in\C^d$, since $H^1$ is continuously embedded in $L^4$. They are also continuous in $t$. So~\eqref{eq:start} and~\eqref{eq:DP} hold, and the proofs of Theorems~\ref{thm:four}(b) and~\ref{thm:even} apply word for word.
\end{proof}

\section{Formal verification and provenance}\label{sec:provenance}

\subsection*{Lean}
{\sloppy Theorems~\ref{thm:four}, \ref{thm:even}, \ref{thm:three} and~\ref{thm:full} and Proposition~\ref{prop:rate} have been proved formally in Lean~4 (version 4.35.0) with Mathlib. The formal statements are called \texttt{four\_mode\_protection}, \texttt{even\_mode\_protection} and \texttt{rectangle\_transfer}, in the namespace \texttt{WaveGroups}, and \texttt{full\_protection} and \texttt{initial\_mean\_rate}, in the namespace \texttt{WavesFull}. Apart from \texttt{full\_protection}, which is described below, they have the same hypotheses as the statements here. The proofs use no axioms besides \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. Apart from \texttt{full\_protection}, the formal statements differ from the text only in form. They are about equation~\eqref{eq:ode} for the amplitudes, and the term $\frac\lambda2\int|\psi|^4dx$ is written as the finite sum $\frac g2\re\sum_j\cc{a_j}C_j(a)$, which is the same by~\eqref{eq:four-id}. The maxima over $[0,T]$ are written as suprema. Each of the three statements in \texttt{WaveGroups} asserts that there is a flow with the stated properties. Its uniqueness and the conservation laws are part of \texttt{four\_mode\_protection} only. The statement \texttt{initial\_mean\_rate} is about any family of solutions of~\eqref{eq:ode}, one for each initial value. By Theorem~\ref{thm:four}(a) there is exactly one. In \texttt{rectangle\_transfer} the relative entropy is written as the mean of $\log(1+\delta h)$ under $P_\delta$. In \texttt{full\_protection} a family of solutions $\psi$, one for each initial value in $\C^d$, is given as a hypothesis. They have to be continuously differentiable in time as continuous functions on the torus, and near every time the numbers $(1+|k|^2)(|\hat\psi_k|^2+|\partial_t\hat\psi_k|^2)$ have to be bounded by a summable family that does not depend on the time. Smooth solutions have these properties. At each time the coefficients of the original modes have to depend measurably on $a(0)$, which follows from the known continuous dependence on the initial data~\cite[pp.~2--3]{BGT05}. The equation is written for all Fourier coefficients of $u(t,y)=L^{3/2}\psi(t,Ly)$ on the unit torus, and the interaction term is $\frac g2\int|u|^4dy$.\par}

The following have not been formalized: the known facts on the equation without the projection in the first paragraph of the proof of Theorem~\ref{thm:full} (existence, uniqueness, smoothness and continuous dependence), the step from them to the hypotheses of \texttt{full\_protection}, the consequences for $\mu\to0$ stated after Theorem~\ref{thm:even}, the remarks in the introduction, and the constant $3$ in place of $6$ in the proof of Theorem~\ref{thm:three}(d). The files are available at \url{https://github.com/cozuya/coldharvest-lean-proofs}. This paper refers to commit \href{https://github.com/cozuya/coldharvest-lean-proofs/tree/3d051e6429feae5527e5af64ec1eb649eadf7c0f}{\texttt{3d051e6429fe}}.

\subsection*{Use of AI}
The question, the theorems and the proofs were produced by AI systems, as follows.
\begin{itemize}
\item GPT-6.3 Astra (OpenAI) was shown short summaries of recent preprints that prove that something cannot be known or told apart, and was asked to carry the lesson of one of them into another field. It asked the question described under ``Limits of the result''. Only the idea came from a paper on the folding of chromosomes~\cite{Goe26}.
\item In separate sessions GPT-6.3 Astra and Claude Opus 5.6 (Anthropic) worked on the question and then checked each other's results. Claude Opus 5.6 found that matching groups of $K\ge4$ modes protects the intensities for a time that grows with $K$, with and without the projection. GPT-6.3 Astra found that resonant rectangles can hide dependence.
\item GPT-6.3 Astra wrote the formal statement, with the explicit bounds and the four-wave law $P_\delta$, and a detailed proof for it, and GPT-6.2 Sol (OpenAI) criticized the statement. In separate sessions GPT-6.3 Astra and Claude Opus 5.6 compared the statement with the claims. GPT-6.3 Astra wrote the Lean proof.
\item Both GPT-6.3 Astra and Claude Opus 5.6 searched for earlier work, on the question and again on the results.
\item Claude Opus 5.6 wrote the text of this paper, including Proposition~\ref{prop:rate}, and GPT-6.3 Astra checked the drafts.
\item For version 2, Claude Opus 5.6 reviewed version 1. GPT-6.3 Astra wrote the formal statements of Theorem~\ref{thm:full} and Proposition~\ref{prop:rate} and their Lean proofs, and GPT-6.2 Sol criticized the statements. Claude Opus 5.6 wrote the changes, and separate sessions of GPT-6.3 Astra and Claude Opus 5.6 checked them.
\end{itemize}
Chris Ozols directed the work and submits the paper. No human authorship of the mathematics is claimed. To our knowledge, no human expert has checked the proofs.

\subsection*{Earlier work}
We found no earlier statement of Theorems~\ref{thm:four}, \ref{thm:even}, \ref{thm:three} and~\ref{thm:full} in searches through December 31, 2026, but those searches were not exhaustive. The method for the first, second and last of them and the dynamics of a single resonant quartet were known, as described in the introduction. We know \cite{Bre64}, \cite{FS20} and~\cite{BS66} only from their abstracts, and~\cite{Bou93} only from later work. The paper~\cite{BS66} on random waves that need not be Gaussian, and later work in this line such as~\cite{BN69}, which we could not open, may contain statements close to ours.

\end{document}